\documentclass[12pt,oneside]{article}
\usepackage[a5paper,hmargin=21mm,top=21mm,bottom=24mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage[hidelinks,pdfauthor={David Ganz},pdftitle={The two-summand case of the Erd\H{o}s similarity conjecture with independent dilations}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\newcommand{\R}{\mathbb R}
\newcommand{\T}{\mathbb T}
\newcommand{\dist}[1]{\left\|#1\right\|_{\T}}
\title{\Large\bfseries The two-summand case of the Erd\H{o}s similarity conjecture with independent dilations}
\author{David Ganz}
\date{December 2026}
\begin{document}
\maketitle
\begin{abstract}
We prove the two-summand case of the Erd\H{o}s similarity conjecture. For any infinite sets $X,Y\subset\mathbb R$ and any $\eta>0$, a single compact set $E\subset[0,1]$ of Lebesgue measure greater than $1-\eta$ contains no translate of $sX+tY$ for any nonzero real $s,t$. Bourgain proved non-universality for sums of three arbitrary infinite sets. For two summands we remove the spacing assumptions in earlier results. The proof assigns a finite list of frequencies to rows of a sumset. Choosing the column scales in reverse order makes one phase test suffice for all rows and all dilations in a fixed pair of scale ranges. The same compact set can exclude every translate of $f(X)+g(Y)$ for all bi-Lipschitz maps $f,g$ into the line. A second proof gives a criterion for large approximate additive grids with missing entries.
\end{abstract}
\clearpage
\tableofcontents
\clearpage

\section{The two-summand theorem}
A set $A\subset\R$ is \emph{measure universal} if every measurable subset of $\R$ of positive Lebesgue measure contains $a+sA$ for some $a\in\R$ and $s\ne0$. Erd\H{o}s conjectured that no infinite set is measure universal \cite{erdos,survey}. Write $|E|$ for Lebesgue measure and $sX+tY=\{sx+ty:x\in X,\ y\in Y\}$.

\begin{theorem}\label{main}
Let $X,Y\subset\R$ be infinite. For every $\eta>0$ there exists a compact $E\subset[0,1]$ with $|E|>1-\eta$ such that
\[
 a+sX+tY\not\subseteq E
 \qquad\text{for all }a,s,t\in\R\text{ with }st\ne0.
\]
\end{theorem}

Taking $t=s$ and $t=-s$ shows that the same set avoids all similar copies of both $X+Y$ and $X-Y$. The summands may coincide. The theorem leaves the conjecture for a single arbitrary infinite set open.

The theorem fixes $E$ before choosing the three parameters. Equivalently, it excludes all nonconstant affine images of $X+\lambda Y$ simultaneously for every $\lambda\ne0$. Indeed, take $t=s\lambda$. A countable intersection of conclusions for individual ratios would still leave uncountably many ratios untreated.

\begin{corollary}
If $\overline A$ contains $X+Y$ for infinite $X,Y$, then $A$ fails measure universality.
\end{corollary}
\begin{proof}
Choose $0<\eta<1$. If $a+sA\subset E$ with $s\ne0$, closedness gives $a+s\overline A\subset E$. Apply Theorem~\ref{main} with equal multipliers.
\end{proof}

\subsection{How sparse can the summands be?}
Bourgain \cite{bourgain} proved non-universality for the sum of three arbitrary infinite sets. For two sets, Mora Cuellar et al.\ \cite[Theorem 2]{mora} allow one arbitrary infinite summand when the other contains a lacunary sequence $(b_n)$ with $-\log b_n=O(n)$. An argument by OpenAI Codex in Cinna Davis's collection \cite{davis} allows finite subsets $P$ of one summand with $m=\#P\to\infty$ and
\[
 \log\bigl(\operatorname{diam}(P)/\min_{x\ne y\in P}|x-y|\bigr)
 =o(m^2/\log m).
\]
Here $\#P$ denotes cardinality. Theorem~\ref{main} requires no condition on the spacing of either summand.

The conclusion of \cite{davis} treats translates of $t(X+Y)$ and $t(X-Y)$ for $t\ne0$. To see the effect of removing the spacing condition we must check \emph{all} choices of $P$. Large gaps in an enumeration would prove little if other selections had small aspect ratio.

\begin{example}\label{sparse}
Take $X=\{2^{-2^n}:n\ge1\}$ and $Y=\{3^{-2^n}:n\ge1\}$. For either base $b$, let $P$ consist of $m\ge3$ terms with indices $n_1<\cdots<n_m$. Since each term is at most half its predecessor, its diameter is at least $b^{-2^{n_1}}/2$, while the last two terms are at distance at most $b^{-2^{n_{m-1}}}$. Since $n_{m-1}\ge n_1+m-2$, the logarithm above is at least
$(2^{m-2}-1)2^{n_1}\log b-\log 2$. Neither summand meets the criterion of \cite{davis}, even after passing to arbitrary finite subsets of growing size.

\end{example}

\subsection{Why rows help}
Fix several elements of the first summand. Adding the second summand to each produces rows with exactly the same displacements. A row whose phases are well distributed on the circle meets every translate of a sufficiently long arc. One can therefore choose a row using only its phase increments and decide later which entry meets the arc.

Deleting a thin periodic set for each frequency separately would add their measures. Instead, each point $z$ receives one number $B(z)$, assembled from a finite sequence of labels. We perform a single test
\[
 \dist{B(z)z+\gamma}<p,\qquad
 \dist{r}=\min_{n\in\mathbb Z}|r-n|.
\]
Here $\T=\R/\mathbb Z$ and $p$ is a small positive number. For fixed measurable $B$, averaging over $\gamma$ modulo one gives cost $2p$ on the unit interval. To use this calculation we prove that every configuration surviving certain preliminary deletions meets the test for \emph{every} $\gamma$.

First restrict both multipliers to absolute values in $[1,2]$. At a suitable stage, every possible label occurs on a row. The earlier stages contribute a common frequency on those rows. The later stages need not agree at all. Choosing the column offsets of the stages in reverse order ensures that these later contributions change the phase increments by very little. This permits arbitrary gaps between successive scales.

The proof of Theorem~\ref{main} concludes in Section~\ref{global}. Theorem~\ref{ph:radial} allows independent changes of scale at individual points. The finite version in Appendix~\ref{gr:section} allows errors separately at each entry. In particular, Corollary~\ref{ph:bilip} allows arbitrary bi-Lipschitz images of the two sets separately. Theorem~\ref{gr:dense} only needs a fixed positive fraction of pairs in an approximate grid. The proofs still use agreement across rows, either exact or approximate.

\section{Earlier avoidance results}\label{lit:prior}

Erd\H{o}s posed the question for one prescribed infinite subset of the line in \cite[Problem 4.33.7]{erdos}. He observed that it suffices to handle countable sets with zero as their sole accumulation point, omitting zero itself. Indeed, from a bounded infinite set one may extract a sequence of distinct points converging from one side to a limit, translate that limit to zero and, if necessary, reflect. Any set avoiding the resulting sequence up to similarity also avoids the original pattern. The unbounded case follows by taking a bounded ambient set. For historical accounts see Svetic \cite{survey} and Jung, Lai and Mooroogen \cite{jlm}.

\subsection{Which quantifiers matter?}

For a family of real patterns closed under all nonconstant affine transformations, the existence of one measurable avoiding set of positive measure already implies the existence of compact avoiding sets of arbitrarily large measure in $[0,1]$. To see this, take a density point of the given avoiding set. A sufficiently small interval about it has relative measure exceeding $1-\eta$. Map this interval affinely onto $[0,1]$ and apply inner regularity. A forbidden pattern in the resulting compact set would pull back to a member of the same family in the original avoiding set. This applies both to the similarity class of a single sumset and to the full family in Theorem~\ref{main}.

A nonzero ratio $r$ determines its own pattern $X+rY$. For this pattern, avoidance up to similarity excludes all translates of $sX+tY$ with $t/s=r$. Theorem~\ref{main} uses the same compact set for every ratio $r\ne0$. For a countable list of ratios, separate near-full-measure statements could be combined by assigning summable error budgets and intersecting the compact sets. There is no such assignment of strictly positive summable budgets to all real ratios. Nor is a dense countable list enough by a continuity argument. For a closed ambient set the condition that a given copy is contained in it is closed in the parameters, and closedness alone does not imply that a nonempty set of parameters meets a dense list.

\subsection{From three summands to two}

Bourgain \cite{bourgain} proved that a sum of three arbitrary infinite subsets of the line is never measure universal. An immediate application handles $X+Y$ whenever, for instance, $Y$ contains a translate of a sum of two infinite sets. The issue is what happens in the absence of any such decomposition. Mora Cuellar, Iosevich, Kulkarni, Rojas Aravena and Yavicoli \cite[Introduction]{mora} singled out the two-set case and proved several sufficient conditions. To compare them with Theorem~\ref{main}, call a positive sequence $(b_i)$ lacunary if $b_{i+1}\le q b_i$ for some fixed $q<1$, and write
\[
 I_b(W)=\#\{i:b_i\ge e^{-W}\}.
\]
For lacunary sequences $(b_i)$ in $X$ and $(d_j)$ in $Y$, a sufficient condition in \cite[Theorem 1]{mora} for non-universality of both $X+Y$ and $X-Y$ is
\[
 \limsup_{W\to\infty}\frac{I_b(W) I_d(W)}{W}=\infty.
\]
If $-\log b_i=O(i)$, the other summand can be any infinite set \cite[Theorem 2]{mora}. More generally, in a bounded interval containing infinitely many points of $X$, let $N_X(W)$ be the maximum number of points of $X$ at mutual distances at least $2e^{-W}$. A sufficient packing condition from \cite[Theorem 3]{mora} is
\[
 \limsup_{W\to\infty}
 \frac{\min\{N_X(W),I_d(W)\}I_d(W)}{W}
 =\infty .
\]
These criteria allow the two sets to have very different distributions. Their force comes from having enough points at suitable scales. In Theorem~\ref{main}, both sets can supply points arbitrarily slowly as the scale decreases.

\subsection{Reciprocal frequencies}

For a finite set $P$ with $m=\#P\ge2$ define
\[
 R(P)=\frac{\operatorname{diam} P}
 {\min\{|x-y|:x,y\in P,\ x\ne y\}}.
\]
The criterion of Kolountzakis \cite{kol}, in the finite-gap form discussed in \cite[Theorem 9]{mora}, implies non-universality for a set containing arbitrarily large finite subsets along which $\log R(P)=o(m)$. The criterion can be applied to the sumset itself, which may contain much better separated finite configurations than either of its summands.

The proof note by OpenAI Codex in Cinna Davis's collection \cite{davis} uses the two summands in distinct roles. Its hypothesis on $X$ is the existence of finite $P\subset X$, with $m\to\infty$, along which
\[
 \log R(P)=o\bigl(m^2/\log m\bigr).
\]
The second set $Y$ is any infinite set. For each $\eta>0$ the stated conclusion gives one compact set of measure greater than $1-\eta$ in the unit interval avoiding every translate of $t(X+Y)$ and $t(X-Y)$ for all $t\ne0$. For example, the first $m$ reciprocal factorials have diameter at most one and minimum separation at least $1/m!$. Thus $\log R(P)\le m\log m$, which meets this hypothesis.

We explain the connection because the earlier method already permits unrestricted gaps between the small offsets taken from $Y$. The note \cite{davis} uses a frequency of the form
\[
 \lambda=\sum_{j=1}^k\frac{r_j}{B b_j}
\]
with random integer digits $r_j$ and rapidly decreasing offsets $b_j$. At a given dilation the digits can be exposed from the smallest offset upwards. The effect on an already treated phase is then small. A finite partition of the phase parameters controls variation in the dilation. Independent trials in spatial intervals supply candidate frequencies at different rows. In that proof the count of possible intervals depends on $R(P)$.

The present proof uses the same reciprocal structure. It prescribes a target for every offset and makes all the candidate digit vectors available in one stage. The number of vectors can therefore be fixed before choosing the scales. The row tests supply every vector at a stage selected by the base point. Different stages contribute to a common frequency at each point, so a separate measure budget for each candidate is unnecessary. Choosing the offsets in reverse stage order controls the contribution from stages whose labels may vary between rows. This is how the proof dispenses with any restriction on $R(P)$.

\subsection{How sparse can the sumset itself be?}

The following example addresses two possible shortcuts. Even the whole sumset may fail the finite-gap criterion, and an application of Bourgain's theorem by finding a three-fold infinite sum inside it may also be impossible.

\begin{proposition}\label{lit:example}
Put $c_j=8^{-2^j}$ for $j\ge1$, and let
\[
 X_*=\{c_{2i}:i\ge1\},\qquad
 Y_*=\{c_{2i-1}:i\ge1\}.
\]
Then $S=X_*+Y_*$ contains no sum of three infinite sets. Moreover, uniformly over all finite $P\subset S$ of cardinality $m$,
\[
 \frac{\log R(P)}{m^2}\longrightarrow\infty
 \qquad (m\to\infty).
\]
\end{proposition}

\begin{proof}
A point of $S$ has a unique pair of indices, one even and one odd. In base eight the digits at the corresponding two positions are one and all others are zero. In an equality $p_1+p_2=p_3+p_4$ of sums of points of $S$, there is no carrying. Thus the multisets of even indices on the two sides agree, and so do the multisets of odd indices.

Suppose $S$ contains the eight distinct vertices of a cube
\[
 p_\epsilon=a+\epsilon_1h_1+\epsilon_2h_2+\epsilon_3h_3,
 \qquad \epsilon\in\{0,1\}^3.
\]
At the vertex $p_{(0,0,0)}$, each incident edge changes at least one index. Two edges must change the same kind of index. In the face spanned by these edges, the sum of the two neighbors equals the sum of the base vertex and the opposite vertex. The original index of that kind is absent on the neighbors' side and present on the other, a contradiction. Any sum of three infinite sets contains such a cube. Choose one base element in each set and then a second element in each in succession, avoiding the finitely many differences that make a new vertex coincide with an old one.

For distinct $p,q\in S$ let $j(p,q)$ be the first index at which their digits differ. Since $c_{j+1}/c_j\le1/64$, the trailing terms have total absolute value at most $c_j/63$. In particular
\[
 c_j/2\le |p-q|\le 2c_j,\qquad j=j(p,q).
\]
Let $a,b$ be the minimum and maximum of $j(p,q)$ over distinct pairs in $P$. Restricting the digit strings to indices from $a$ to $b$ still separates all $m$ points. Each string has at most one index of each parity, with either absent. Thus $m\le(b-a+2)^2$. Comparing the distances of pairs realizing $a$ and $b$ yields
\[
 \log R(P)\ge (2^b-2^a)\log 8-\log 4.
\]
Since $b-a\ge\sqrt m-2$ and $a\ge1$, this gives the asserted uniform divergence.
\end{proof}

Each summand in this example has only $O(\log W)$ points above $e^{-W}$. The packing number at separation $2e^{-W}$ is also $O(\log W)$, since at most one point below $e^{-W}$ can be retained. Consequently the two counting conditions above fail. Each summand occurs up to translation inside $S$, so the proposition also rules out the displayed hypothesis from \cite{davis} on either summand. These statements concern the particular criteria just described. They do not preclude a different argument for this example.

The same calculation distinguishes this example from the criterion of Kova\v{c} \cite[Theorem 1]{kovac}. In that criterion a finite configuration has an anchor $c$ and points $c+b_i$ with $b_1>\cdots>b_m>0$. The successive log ratios are at least $\varepsilon\in(0,1]$. With $\ell=\log(e/\varepsilon)$, $B=m/\ell$ and $L=\log(b_1/b_m)$, the hypotheses require $B\to\infty$ and $L=o(m\log\log B)$. But each gap satisfies
\[
 b_i-b_{i+1}\ge (e^\varepsilon-1)b_{i+1}
 \ge\varepsilon b_m.
\]
Including the anchor gives a set $P$ of size $m+1$ with $\log R(P)\le L+\ell-1=o(m\log\log m)$. The proposition precludes such configurations in $S$, even allowing reflection.

\subsection{Maps of a single pattern}

If $X$ itself has a compact avoiding set $E$ of measure greater than $1-\eta$, then fixing any $y\in Y$ shows that the same $E$ avoids every $a+sX+tY$ with $s\ne0$. The geometric sequence theorem of OpenAI, expounded by Iosevich and Yavicoli \cite[Theorem 1.1]{iy}, therefore suffices when $X$ contains a geometric progression with ratio in $(0,1)$. Jiang and Xi \cite{jx} treat positive null sequences with adjacent ratios bounded away from zero eventually. This also gives the desired conclusion whenever one summand contains such a sequence. Both results use the distribution of scales in a single pattern. The periodic tests in the present argument are motivated by the geometric construction in \cite{iy}.

Two related choices of transformation illustrate why the order of the operations matters. Burgin and Yip \cite[Theorem 1.8]{byip} consider a set $A\subset(0,\infty)$ accumulating at zero. For each integer $d\ge1$ they construct a Borel subset of the unit interval of arbitrarily near-full measure avoiding the images of the $(d+3)$-fold sum of $A$ under all nonconstant polynomials of degree at most $d$. In that problem the map acts on the sum. Applying maps to the summands separately preserves a property that a nonlinear map of the sum can destroy. In an array with entries $f(x_i)+g(y_j)$ the difference between any two columns is the same on every row.

Feng, Lai and Xiong \cite[Theorem 1.1]{flx} show that a strictly decreasing positive null sequence $(a_n)$ satisfying
\[
 \limsup_{n\to\infty} a_{n+N}/a_n<1
\]
for some positive integer $N$ admits a bi-Lipschitz image in every measurable set of positive measure. In particular this applies to each of $X_*$ and $Y_*$ above. Finding such images of the individual sets inside a given ambient set places no requirement on the sums of their points. Requiring every cross-sum to lie in the ambient set imposes precisely the compatibility between rows used here.

\section{A finite family of frequencies}
We use the reciprocal frequencies of \cite{davis} and periodic tests motivated by the geometric case of OpenAI, as explained by Iosevich and Yavicoli \cite{iy}. The first point is that the number of frequencies needed for a row can be fixed before we know any of its offsets. 

\begin{lemma}\label{digit}
Let $C\ge2$ be an integer, $k=C$ and $m=(2C)^k$. Enumerate the vectors in $\{0,\ldots,2C-1\}^k$ as $b_1,\ldots,b_m$. Given positive $v_1,\ldots,v_k$ with $v_{j+1}<v_j/(100C)$, set
\[
 B_i=\sum_{j=1}^k\frac{b_{i,j}}{C v_j}.
\]
For every $A\in\R$ and $1\le |t|\le2$ there is an $i$ such that
\[
 \dist{t v_j(A+B_i)-j/k}<3/C
 \qquad(1\le j\le k).
\]
\end{lemma}
\begin{proof}
Choose the digits of one vector in the order $k,k-1,\ldots,1$. At step $j$ the digits with larger indices have already been fixed. Choose $b_j$ so that
\[
 \dist{t v_j A+\sum_{\ell>j}\frac{t v_j b_\ell}{C v_\ell}
                   +\frac{t b_j}{C}-\frac{j}{k}}\le 2/C.
\]
Indeed, the points $bt/C$ modulo one for $0\le b<\lceil C/|t|\rceil$ have maximal circular gap at most $|t|/C$. For positive $t$ this follows by taking consecutive steps up to the first full turn, and negative $t$ reflects the points. All these digits are available. Subsequent choices change the phase at $j$ by at most
\[
 4\sum_{\ell<j}v_j/v_\ell\le 4\sum_{r\ge1}(100C)^{-r}
 =4/(100C-1)<1/C.
\]
The bound uses $v_j/v_\ell<(100C)^{-(j-\ell)}$ when $\ell<j$ and $|t|b_\ell/C<4$. Adding the errors in the circle metric proves the assertion for the completed vector, which occurs in the enumeration.

The direction of the induction is essential. The coefficient of $b_\ell$ at step $j$ can be very large for $\ell>j$. Those digits are already fixed and contribute a known translation on the circle. The digits still to be chosen have small coefficients, uniformly over the intervening scale gaps.
\end{proof}

\section{A finite configuration}
The following construction only needs a finite number of row centers and column shifts. To separate their roles, we even let the centers move independently in prescribed ranges. A configuration includes a base point, each row center and the shifted points in that row. It is enough to test a small part of the full sumset. At stage $h$ we only need the shifts assigned to that stage.

Let $U,V\subset(0,\infty)$ both accumulate at zero. Fix $0<p<1/8$, choose an integer $C\ge100/p$, and use $k,m$ from Lemma~\ref{digit}. Choose a positive integer $D$ so large that $(1-8^{-m})^D<p$. We call each index $h$ from $1$ to $D$ a stage. At one stage we will realize every digit vector, each on its own row.

\begin{lemma}\label{hit}
There exist $u_{h,i}\in U$, $v_{h,j}\in V$ and a measurable $H\subset[0,1]$ with $|H|<4p$ meeting every configuration contained in $[0,1]$ of the form
\[
 \{x\}\cup\{w_{h,i},\, w_{h,i}+t v_{h,j}:
 1\le h\le D,\ 1\le i\le m,\ 1\le j\le k\},
\]
where $u_{h,i}\le |w_{h,i}-x|\le2u_{h,i}$ and $1\le |t|\le2$.
\end{lemma}
\begin{proof}
\emph{Assigning labels.}
Order the $N=Dm$ pairs $(h,i)$ lexicographically, writing $u_n=u_{h,i}$ for $n=(h-1)m+i$. Choose successive terms of $U$ with $u_1<1$ and
\[
 u_{n+1}<p u_n/(1000N)\qquad(1\le n<N).
\]
Put $u_{N+1}=v_*$ for any $0<v_*<p u_N/(1000N)$. All offsets will be below $v_*$.

The numbers $u_n$ refer to displacements from the same base point. Their choice is possible by accumulation at zero, however small the bound prescribed at the next step. The extra number $v_*$ need not lie in either original set.

For each $n$ independently translate $[0,u_n/2)+4u_n\mathbb Z$ uniformly over one period, obtaining $M_n=M_{h,i}$. Let $I_h(z)$ be the least $i$ with $z\notin M_{h,i}$, or zero if there is none. For fixed $x$ the event $I_h(x)=0$ has probability $8^{-m}$, independently over $h$. By integration the expected measure of points of $[0,1]$ having no zero label is $(1-8^{-m})^D<p$. Fix translations for which this measure is less than $p$, and include those points in $H$.

More explicitly, the randomness here is a finite product of normalized Lebesgue measures on the intervals $[0,4u_n)$. A \emph{mask} is the periodic set $M_n$. For each fixed point it has membership probability $(u_n/2)/(4u_n)=1/8$. The $m$ membership events defining a zero label involve different coordinates of the product. The sets of coordinates for distinct stages are disjoint as well. All membership indicators are jointly Borel in the point and the translations, so Tonelli's theorem applies. There is no independence assumption on the labels of different points.

\emph{Protecting the labels.}
Also include all points of $[0,1]$ within $3u_{n+1}$ of $\partial M_n$ for any $n$. The boundary consists of two arithmetic progressions of step $4u_n$. Each has at most $1+(1+6u_{n+1})/(4u_n)$ points in the enlarged interval. Thus at most $10/u_n$ endpoints contribute, and the total cost is at most
\[
 60\sum_{n=1}^N u_{n+1}/u_n< p.
\]

The first deletion is tested at the base point. The second will be used twice, first at the base point and then at a row center. The second use is needed even if the base point is far from every boundary, because the same need not hold at a displaced row.

Suppose a configuration avoids these two deletions. Pick $h$ with $I_h(x)=0$. For each $i$, the row center $w=w_{h,i}$ satisfies
\begin{equation}\label{labels}
 I_\ell(w)=I_\ell(x)\quad(\ell<h),\qquad I_h(w)=i.
\end{equation}
Indeed, at each earlier position $r<n$ the displacement is at most $2u_n\le2u_{r+1}$, so no boundary is crossed. At position $n$ it takes $x$ out of $M_n$, since the displacement exceeds the interval length and is smaller than the gap $7u_n/2$. Moreover $w$ itself survived every boundary deletion. Each shift $t v_{h,j}$ has magnitude less than $2v_*$, so every label of the shifted point agrees with that of $w$.

\emph{Choosing the offsets.}
For each stage $h$, let $B_{h,i}$ be the frequency of Lemma~\ref{digit} for the offsets $v_{h,1},\ldots,v_{h,k}$, and put $B_{h,0}=0$. Choose these blocks in the order $D,D-1,\ldots,1$. When choosing stage $h$, all frequencies in the following sum are already fixed. Take $v_{h,1}\in V$ below $v_*$ so small that
\begin{equation}\label{tail}
 2v_{h,1}\sum_{\ell>h}\max_{0\le i\le m} B_{\ell,i}<p/20.
\end{equation}
Then choose $v_{h,j+1}\in V$ below $v_{h,j}/(100C)$ successively. For clarity, if $S_h$ denotes the sum in \eqref{tail}, the bound
\[
 v_{h,1}<\min\{v_*,p/(40(1+S_h))\}
\]
suffices even at $h=D$, where $S_D=0$. Each bound is positive since every denominator used so far is positive. The size of $S_h$ has no bearing on the number $m$ of rows already chosen.

\emph{One phase test.}
Define $B(z)=\sum_{\ell=1}^D B_{\ell,I_\ell(z)}$. This is a measurable function with finite range. For a uniform $\gamma\in[0,1]$ the set
\[
 H_\gamma=\{z\in[0,1]:\dist{B(z)z+\gamma}<p\}
\]
has expected measure $2p$, by integration first in $\gamma$. Fix $\gamma$ with $|H_\gamma|\le2p$ and add $H_\gamma$ to $H$. This gives $|H|<4p$.

The choice of $\gamma$ uses only the function $B$. Indeed, for every fixed $z$ the set of shifts passing the test is a circular arc of length $2p$. This remains true even when $B(z)=0$. Integrating in $z$ proves the asserted expectation. It remains to show that the chosen set works simultaneously for all configurations. The next argument works for an arbitrary shift.

For the stage $h$ in \eqref{labels}, put $A=\sum_{\ell<h}B_{\ell,I_\ell(x)}$. This is the same contribution on every row of stage $h$. Apply Lemma~\ref{digit} to $A,t$ and the offsets of this stage, and take $w=w_{h,i}$ for the resulting $i$. The terms in $B(w)$ from stages $\ell>h$ may vary across rows. Their effect on each phase increment is bounded by \eqref{tail}, so
\[
 \dist{t v_{h,j}B(w)-j/k}<3/C+p/20\qquad(1\le j\le k).
\]
Only now choose $j$ with $\dist{B(w)w+\gamma+j/k}\le1/(2k)$. This is possible for every value of the base phase, since the $k$ grid points are equally spaced. For $z=w+t v_{h,j}$ we have $B(z)=B(w)$ by label stability. Hence
\[
 \dist{B(z)z+\gamma}<1/(2k)+3/C+p/20<p.
\]
Here the right side before the last inequality is at most $17p/200$, since $k=C\ge100/p$. In particular the strict test succeeds even in a tie between two nearest grid points. Thus $z\in H_\gamma$. This proves the lemma.
\end{proof}

The order of choice matters twice. The common contribution $A$ can be arbitrarily large because the digit lemma works for every $A$. The remaining contribution can depend on the row because its product with each offset is small. Neither estimate involves the number of scales that the original sets skip.

\section{Independent dilations}\label{global}
\begin{proof}[Proof of Theorem~\ref{main}]
If either summand is unbounded, fixing a point of the other shows that every permitted sum is unbounded. Take $E=[0,1]$. Otherwise choose accumulation points $x_0,y_0$ of $X,Y$ and signs $\sigma,\tau\in\{-1,1\}$ such that
\[
 U=\{u>0:x_0+\sigma u\in X\},\qquad
 V=\{v>0:y_0+\tau v\in Y\}
\]
both accumulate at zero. Such signs exist by approaching each accumulation point from one side.

Choose $0<p_{r,q}<1/8$ for $(r,q)\in\mathbb Z^2$ with $\sum_{r,q}4p_{r,q}<\eta$. Apply Lemma~\ref{hit} to $2^r U,2^q V$ with parameter $p_{r,q}$, obtaining $H_{r,q}$. For example, one may take $p_{r,q}=2^{-|r|-|q|}\min\{1,\eta\}/100$, since $\sum_{r\in\mathbb Z}2^{-|r|}=3$. Each pair uses its own finite configuration and its own shift.

The measurable set $[0,1]\setminus\bigcup_{r,q} H_{r,q}$ has measure greater than $1-\eta$. By inner regularity it contains a compact set $E$ of measure greater than $1-\eta$.

Suppose $a+sX+tY\subseteq E$ with $st\ne0$. Closedness gives $a+s\overline X+t\overline Y\subseteq E$ by taking limits in each variable. In particular $x=a+sx_0+ty_0\in E$. Choose integers $r,q$ with $2^r\le |s|<2^{r+1}$ and $2^q\le |t|<2^{q+1}$. Put $s'=s\sigma/2^r$ and $t'=t\tau/2^q$. For the scales selected in this pair of bands, all points
\[
 w_{h,i}=x+s' u_{h,i},\qquad w_{h,i}+t' v_{h,j}
\]
belong to $E$. In detail, write $u_{h,i}=2^r u$ and $v_{h,j}=2^q v$ with $u\in U$, $v\in V$. Then
\begin{align*}
 w_{h,i}&=a+s(x_0+\sigma u)+ty_0,\\
 w_{h,i}+t'v_{h,j}&=a+s(x_0+\sigma u)+t(y_0+\tau v).
\end{align*}
The first inclusion uses a limit in the second coordinate alone. The second point is an original sum. The base point uses both limits. Since $1\le |s'|,|t'|<2$, together with $x$ they form a configuration meeting $H_{r,q}$ by Lemma~\ref{hit}. This contradicts the choice of $E$.
\end{proof}

\section{Finite witnesses}\label{witnesses}

The construction uses averaging twice. Both uses can be replaced by finite choices when the scales are rational. There is also a converse to the passage from finite configurations to infinite patterns. In each bounded range of parameters, compactness turns any successful compact avoiding set into a finite witness. We give the details to make precise what a finite check of an avoidance statement can establish.

\subsection{Choosing the masks one at a time}

Use the notation of Lemma~\ref{hit}. Think of $[0,1]$ as a set of base points. Let $W$ be the set of points for which none of the previous stages has yet supplied a zero label. Initially $W=[0,1]$. During the current stage, we seek to cover a definite proportion of $W$ by the intersection of the $m$ masks.

\begin{lemma}\label{maskchoice}
For a measurable $W\subset[0,1]$ and prescribed positive scales $u_1,\dots,u_m$, one may choose translations of the masks successively so that
\[
 |W\cap M_1\cap\cdots\cap M_m|\ge 8^{-m}|W|.
\]
If the scales are rational and $W$ is a finite union of intervals with rational endpoints, rational translations suffice. The endpoint conventions of the intervals do not affect either assertion.
\end{lemma}
\begin{proof}
Write $W_0=W$. When $W_{i-1}$ is known, put $M=[0,u_i/2)+4u_i\mathbb Z$. By periodicity,
\[
 \frac{1}{4u_i}\int_0^{4u_i}
 |W_{i-1}\cap(M+\tau)|\,d\tau
 =\frac18|W_{i-1}|.
\]
Indeed for each fixed $z$ the translations in a period with $z\in M+\tau$ have total length $u_i/2$. Take a translation attaining at least the average, and let $W_i$ be the intersection. Iterating gives the first assertion.

For the rational claim it suffices to maximize the intersection length as a function of $\tau$ on the closed period. Only finitely many translated mask intervals can meet $[0,1]$ as $\tau$ varies over this period. Use disjoint intervals for $W_{i-1}$, ignoring finitely many endpoints for the length calculation. The contribution of $[a,b]$ and $[c+\tau,d+\tau]$ is
\[
 \max\{0,\min(b,d+\tau)-\max(a,c+\tau)\}.
\]
This is continuous and piecewise affine. Breakpoints belong to the finite set of differences between the fixed and moving endpoints. With rational data these differences are rational. The maximum of the sum is attained at a breakpoint or an endpoint of the period, so a rational maximizer exists. Intersecting with the chosen translated mask preserves the required description for the next step.
\end{proof}

At the end of a stage replace $W$ by its difference with the intersection of that stage's masks. The measure remaining is at most $(1-8^{-m})|W|$. Hence after $D$ stages the unserved base points have total measure at most $(1-8^{-m})^D<p$. This gives exactly the first deletion in the proof of Lemma~\ref{hit}. All the boundary estimates are uniform over the translations. In particular the choice of a later mask need not preserve the positions of the endpoints of any earlier mask relative to its own intervals.

\subsection{The final shift and the open deletion}

\begin{proposition}\label{rational}
Suppose that $p$ and all selected distances, including $v_*$, in Lemma~\ref{hit} are rational. There is a finite procedure using rational arithmetic that produces a relatively open set in $[0,1]$ meeting all the configurations of that lemma. Its measure is less than $4p$, and it is a finite union of intervals with rational endpoints relative to $[0,1]$.
\end{proposition}
\begin{proof}
Use Lemma~\ref{maskchoice}. The first deletion and the boundary neighborhoods are finite unions of intervals, possibly including isolated endpoints, with rational data. Subdivide $[0,1]$ at all mask endpoints in it. On every complementary interval the function $B$ is a constant $b\in\mathbb Q$, because the digits are integers and the column scales are rational.

For $b\ne0$, on one such interval the condition
$\dist{bz+\gamma}<p$ is the union over integers $n$ of
\[
 n-p-\gamma<bz<n+p-\gamma.
\]
Only finitely many $n$ can occur as $z$ and $\gamma$ vary in $[0,1]$, since $|bz+\gamma|\le |b|+1$. For each $n$ the endpoints of the test interval in $z$ are rational affine functions of $\gamma$ after ordering them according to the sign of $b$. Consequently the measure of its intersection with the fixed interval is a continuous piecewise affine function of $\gamma$ with rational breakpoints. For different $n$ the test intervals are disjoint since $2p<1$.

On an interval where $b=0$, the contribution is its length times the indicator of $\dist{\gamma}<p$. This function can jump. To include this case, subdivide the shift interval at $0,1,p,1-p$ and at all the breakpoints obtained for $b\ne0$. Evaluate the deletion measure at each subdivision point and at the midpoint of each complementary interval. The function is affine on each such open interval, so its mean there is exactly its midpoint value. The mean over $[0,1]$ is $2p$. At least one midpoint therefore gives measure at most $2p$.

Fix this rational shift. The entire deletion, including all decisions at subdivision endpoints in the spatial variable, is now a finite union of intervals and points with rational endpoints. Its measure is strictly less than $4p$. Enlarge every nonempty component slightly at both ends by a common positive rational amount and intersect with $[0,1]$. If there are $r>0$ components, an amount less than $(4p-|H|)/(2r)$ suffices. The empty deletion needs no change. Enlargement keeps every hit and gives the claimed relative openness.
\end{proof}

This procedure presupposes the actual selected rational distances. It does not require that arbitrary real summands contain rational differences. The following compactness argument gives rational \emph{deletion endpoints} without such a hypothesis.

\subsection{A finite criterion for two parameters}

Write $I=[0,1]$, $J=[-2,-1]\cup[1,2]$. For finite nonempty $P,Q\subset\R$ let $c(P,Q)$ be the infimum of $|H|$ over relatively open $H\subset I$ such that
\[
 a+sP+tQ\subset I
 \quad\Longrightarrow\quad
 (a+sP+tQ)\cap H\ne\varnothing
\]
for every real $a$ and $s,t\in J$. The cost is zero if no copy fits. Given nonempty $X,Y$ and integers $r,q$, define
\[
 C_{r,q}(X,Y)=\inf_{P,Q} c(2^r P,2^q Q),
\]
where the infimum runs over all nonempty finite $P\subset X$ and $Q\subset Y$. This definition uses actual finite subsets. It makes no reference to their closures or limit points.

\begin{proposition}\label{cost}
For any nonempty $X,Y\subset\R$ the following are equivalent.
\begin{enumerate}
\item For every $\eta>0$ the conclusion of Theorem~\ref{main} holds for this pair.
\item $C_{r,q}(X,Y)=0$ for all integers $r,q$.
\item For every integer $d$, the equality $C_{r,r+d}(X,Y)=0$ holds for arbitrarily negative $r$.
\end{enumerate}
In the second and third conditions one can restrict the deletions to finite unions of relatively open intervals with rational endpoints.
\end{proposition}
\begin{proof}
Assume the first condition and fix $r,q$ and $\eta>0$. Choose a compact avoiding set $E$ as in that condition. Fix $x_0\in X$ and $y_0\in Y$. In this proof the two points are actual members of the summands. Put
\[
 T_{x,y}(a,s,t)=a+s2^r x+t2^q y.
\]
Consider the space of parameters
\[
 K=\{(a,s,t)\in\R\times J^2:T_{x_0,y_0}(a,s,t)\in E\}.
\]
It is closed by continuity, and it is bounded since
\[
 |a|\le1+2^{r+1}|x_0|+2^{q+1}|y_0|.
\]
For every parameter in $K$ at least one $T_{x,y}$ lies outside $E$. The sets $\{T_{x,y}\notin E\}$ are open, so compactness gives a finite subcover of $K$. Collect the two coordinates of all pairs used in this subcover into $P,Q$ respectively, including the fixed points $x_0,y_0$.

If a copy of the resulting rectangle lies in $I$ and misses $I\setminus E$, all its entries lie in $E$. In particular its parameter belongs to $K$, where a member of the finite subcover excludes one of the entries. This contradiction proves $c(2^rP,2^qQ)<\eta$ and hence the second condition.

Conversely choose, for every $(r,q)$, a finite rectangle and a deletion in the definition of $C_{r,q}$ with cost less than $\eta 2^{-|r|-|q|}/10$. The complement in $I$ of the union of the deletions is compact and has measure greater than $1-\eta$, since the weights without the factor $\eta/10$ sum to nine. Any proposed copy in this compact set has its two multipliers in some $2^r J$ and $2^q J$. Its selected finite rectangle contradicts the deletion for this pair of indices.

The second condition implies the third. To see the converse, shrinking a copy by $2^{-h}$ towards zero for an integer $h\ge0$ keeps it inside $I$. If $H$ works for $2^rP,2^qQ$, then $I\cap 2^h H$ works for $2^{r+h}P,2^{q+h}Q$. It is relatively open in $I$, since it is the inverse image of $H$ under $z\mapsto 2^{-h}z$ from $I$ to $I$. Its measure is at most $2^h|H|$. Thus
\[
 C_{r+h,q+h}(X,Y)\le 2^h C_{r,q}(X,Y).
\]
Starting sufficiently far down the diagonal of fixed difference $d=q-r$ gives the desired vanishing. This scaling argument shifts both indices together. It gives no comparison between different ratios.

Finally, for fixed finite nonempty factors the set of parameters for which the whole rectangle lies in $I$ is compact by the same anchored bound. Express a working relatively open deletion as a union of rational open intervals intersected with $I$. For every allowed parameter an entry lies in one such interval. The conditions that a particular entry lie in a particular open interval give an open cover of the compact parameter set. A finite subcover supplies the required finite union, contained in the original deletion.
\end{proof}

\subsection{Checking a finite witness exactly}

For rational finite $P,Q$ and a proposed rational open deletion $H$, the assertion in the definition of $c(P,Q)$ can be decided by finitely many linear inequalities. Write $I\setminus H$ as a union of disjoint closed intervals $[l_\nu,r_\nu]$, allowing degenerate intervals. An empty complement gives immediate success. Otherwise choose one of the two sign intervals for each multiplier and assign a component $\nu(x,y)$ to every pair of points. A missed copy with this assignment exists exactly when
\[
 l_{\nu(x,y)}\le a+sx+ty\le r_{\nu(x,y)}
 \qquad(x\in P,\ y\in Q)
\]
is feasible within the chosen sign intervals.

For completeness, each inequality involving $a$ gives a lower or upper bound on it. Impose every lower bound against every upper bound, keeping all constraints independent of $a$. This elimination is exact because finitely many lower and upper bounds have a common solution if and only if the largest lower bound does not exceed the smallest upper bound. Apply the same operation to $s$ and then $t$, retaining the sign restrictions. All arithmetic remains rational. Isolated endpoints are included by the weak inequalities. This checks the continuum of parameters at once for each assignment, and there are only finitely many assignments.

The number of assignments can be very large. The point of the reduction is the exact form of the quantifiers. A successful finite witness establishes the stated cost bound for a single pair of ranges. The general result requires arbitrarily small budgets and all differences of the scale indices, as in Proposition~\ref{cost}.

\section{Separate changes of scale}
\label{ph:section}

The conclusion survives a much larger choice of parameters than two
constant dilations. Fix a point of accumulation in each summand. Allow
each distance to its point of accumulation to change by a factor in a
fixed compact subinterval of $(0,\infty)$, and allow each point to move
to either side of its center. Neither a common factor nor preservation
of the order of the points is required.

\begin{theorem}[Radial changes of scale]\label{ph:radial}
Let $(u_n)_{n\ge1}$ and $(v_n)_{n\ge1}$ be positive real sequences
tending to zero. Given $\eta>0$, there exists a compact set
$E\subset[0,1]$ with $|E|>1-\eta$ having the following property.
For every $x\in\R$ and every two real sequences $(r_n)$ and $(s_n)$
satisfying
\begin{align*}
 0&<\inf_n |r_n|/u_n \le \sup_n |r_n|/u_n<\infty,\\
 0&<\inf_n |s_n|/v_n \le \sup_n |s_n|/v_n<\infty,
\end{align*}
there exist $i,j\ge1$ with $x+r_i+s_j\notin E$.
\end{theorem}

The bounds in this statement may depend on the two sequences being
tested. Even after $E$ has been fixed, one may choose the multipliers
$r_n/u_n$ and $s_n/v_n$ separately for each $n$, subject to these
bounds. Each chosen $s_j$ must still be used in every row. This last
feature is where the sum structure enters the proof.

\begin{corollary}[Independent bi-Lipschitz images]\label{ph:bilip}
For any infinite $X,Y\subset\R$ and $\eta>0$ there exists a compact
$E\subset[0,1]$ of measure greater than $1-\eta$ such that
\[
 a+f(X)+g(Y)\not\subseteq E
\]
for every $a\in\R$ and all bi-Lipschitz maps $f:X\to\R$,
$g:Y\to\R$. The constants of the maps may be arbitrary.
\end{corollary}

\begin{proof}
By a bi-Lipschitz map on $X$ we mean a map satisfying
\[
 c_f|z-z'|\le |f(z)-f(z')|\le C_f|z-z'|
 \qquad(z,z'\in X)
\]
for some $0<c_f\le C_f<\infty$, and likewise on $Y$. If $X$ is
unbounded, fixing $z'$ shows that $f(X)$ is unbounded. The same
argument applies to $Y$, so in either unbounded case one may take
$E=[0,1]$.

Otherwise, choose distinct $x_n\in X$ tending to $x_*$ and distinct
$y_n\in Y$ tending to $y_*$, omitting the limit itself from each
sequence. Apply Theorem~\ref{ph:radial} with
$u_n=|x_n-x_*|$ and $v_n=|y_n-y_*|$. These choices precede the
choice of either map.

Given $f,g$, their upper bounds make $(f(x_n))$ and $(g(y_n))$
Cauchy. Write $\xi,\zeta$ for their limits. Passing to the limit
in the inequalities for $x_n,x_m$ as $m\to\infty$ gives
\[
 c_f u_n\le |f(x_n)-\xi|\le C_f u_n.
\]
An identical estimate holds for $g$. Apply Theorem~\ref{ph:radial}
with $x=a+\xi+\zeta$, $r_n=f(x_n)-\xi$ and
$s_n=g(y_n)-\zeta$. The excluded point is $a+f(x_i)+g(y_j)$.
Neither limiting value has to be attained.
\end{proof}

We give the proof of Theorem~\ref{ph:radial} in detail. Two changes
to the argument for constant dilations are essential. First, one
must approximate phases when the step on the circle is different
at each coordinate. Second, the masks must tolerate a whole interval
of displacements with an arbitrarily large ratio of endpoints.
Partitioning the multipliers into dyadic intervals and assuming that
all the entries of a chosen block lie in one interval would leave
an unjustified selection step.

\subsection{Variable phase increments}

We first separate the approximation problem from the geometry of
the rows. The integer $k$ counts target phases. A second integer
$C$ controls the fineness of the available changes in any one
phase. They need not coincide.

\begin{lemma}\label{ph:digits}
Let $L\ge1$ be real. Choose integers $C>L$ and $k\ge1$, and suppose
$0<q<1$. For $d_1,\ldots,d_k>0$ with $d_{j+1}\le qd_j$, form the
$C^k$ indexed frequencies
\[
 F(b)=\sum_{\ell=1}^k\frac{b_\ell}{C d_\ell},
 \qquad b\in\{0,\ldots,C-1\}^k .
\]
If $1\le |t_j|\le L$ and $\theta_j\in\R$ for $1\le j\le k$, then
for every $A\in\R$ there is one $b$ such that, simultaneously for
all $j$,
\begin{equation}\label{ph:eqapprox}
 \dist{t_j d_j(A+F(b))-\theta_j}
 \le \frac{L}{2C}+\frac{Lq}{1-q}.
\end{equation}
\end{lemma}

\begin{proof}
Write $\alpha=|t_j|/C$ and $M=\lceil1/\alpha\rceil$. Since
$0<\alpha<1$ and $\alpha\ge 1/C$, we have $2\le M\le C$.
The $M$ points
\[
 0,\ \alpha,\ \ldots,\ (M-1)\alpha
\]
have consecutive gaps $\alpha$, and the remaining gap to $1$
lies in $(0,\alpha]$. The greatest distance on the circle from
a point to this list is exactly $\alpha/2$. Indeed the midpoint
of a gap of length $\alpha$ attains that distance, and every point
in a gap lies within half its length of an endpoint. Reflection
preserves all these distances. Thus the same assertion holds with
step $t_j/C$ even if $t_j<0$.

Choose $b_k,b_{k-1},\ldots,b_1$ in that order. At step $j$ the
quantity
\[
 T_j=t_j d_j A+
       \sum_{\ell>j}\frac{t_j d_j b_\ell}{C d_\ell}
\]
has already been determined. Choose $b_j$ between $0$ and $M-1$
so that
\[
 \dist{T_j+t_j b_j/C-\theta_j}\le |t_j|/(2C).
\]
No upper bound on $T_j$ is needed. This accounts in particular for
the possibly large ratios $d_j/d_\ell$ when $\ell>j$.

It remains to include the digits with indices $\ell<j$. Their
total effect on coordinate $j$ is bounded in absolute value by
\begin{align*}
 \left|\sum_{\ell<j}\frac{t_j d_j b_\ell}{C d_\ell}\right|
 &\le |t_j|\frac{C-1}{C}\sum_{\ell<j} q^{j-\ell}\\
 &\le \frac{Lq}{1-q}.
\end{align*}
Adding this error on the circle proves \eqref{ph:eqapprox}.
\end{proof}

The exact half-gap estimate is useful when the allowed multipliers
have a large upper bound. It also identifies the error already
present in the first step of the approximation. If $k=1$ and
$t_1=1$, the available phases for $A=0$ are precisely the $C$
equally spaced points modulo one. A target midway between consecutive
points has distance $1/(2C)$ from the nearest available phase.
The additional term in \eqref{ph:eqapprox} is an upper bound for
the interference of other digits. We make no optimality assertion
for that term or for the number of frequencies.

\subsection{The order of the choices}

For fixed $\theta_1,\ldots,\theta_k$ define their covering radius
on the circle by
\[
 \rho=\sup_{\beta\in\R}\min_{1\le j\le k}\dist{\beta+\theta_j}.
\]
For $\theta_j=j/k$ we have $\rho=1/(2k)$. In fact no $k$ points
of the circle have a smaller radius, since the largest gap has
length at least $1/k$. The following observation explains why the
row to be used may be selected before its base phase is known.

\begin{proposition}\label{ph:phasehit}
Use the hypotheses of Lemma~\ref{ph:digits} and put
$\Delta=L/(2C)+Lq/(1-q)$. Write $F_i$ for the enumeration of
the frequencies, with indices $1\le i\le C^k$. Fix $A$ and
$t_1,\ldots,t_k$. There is an index $i$ such that for every
$\beta\in\R$ and every real $R$ with $L d_1 |R|\le \delta$,
where $\delta\ge0$, some $j$ satisfies
\[
 \dist{\beta+t_jd_j(A+F_i+R)}
 \le \rho+\Delta+\delta.
\]
\end{proposition}

\begin{proof}
Use the index supplied by Lemma~\ref{ph:digits}. For each $j$,
adding $t_j d_j R$ changes its phase by at most $L d_1|R|$.
Given $\beta$, choose the index $j$ nearest to $-\beta$ among
the targets, breaking ties arbitrarily. The triangle inequality
on $\R/\mathbb Z$ gives the result.
\end{proof}

In the application there are row centers $w_i$ and a frequency
function $B$ with
\[
 B(w_i)=A+F_i+R_i.
\]
The number $A$ is common to the rows. The remainders $R_i$ can
differ, and there is no need to bound $B(w_i)w_i$ itself. Provided
$B(w_i+t_jd_j)=B(w_i)$, we have the identity
\begin{align*}
 & B(w_i+t_jd_j)(w_i+t_jd_j)+\gamma \\
 &\qquad= \beta_i+t_jd_j(A+F_i+R_i),\\
 &\beta_i=B(w_i)w_i+\gamma .
\end{align*}
The index $i$ in Proposition~\ref{ph:phasehit} works for
$\beta=\beta_i$ even though this phase depends on $i$. It also
works for $R=R_i$ as soon as the remainder bound holds. The factors $t_j$ are inputs to the choice of $i$.
Allowing them to vary with $i$ as well would change the order of
the quantifiers in the proposition.

\subsection{A bounded range of multipliers}

Let $U,V\subset(0,\infty)$ have zero as a limit point. We will
use the following statement with arbitrarily large $L$. The
letters $e_{h,i}$ and $d_{h,j}$ denote positive reference distances,
while $w_{h,i}$ and $z_{h,j}$ denote the actual centers and
displacements.

\begin{lemma}\label{ph:large}
Given $L\ge1$ and $0<p<1/8$, there are integers $D,m,k\ge1$,
numbers $e_{h,i}\in U$ and $d_{h,j}\in V$, and a measurable
$H\subset[0,1]$ with $|H|<4p$, as follows. The indices range over
$1\le h\le D$, $1\le i\le m$, $1\le j\le k$. Every set
\[
 \{x\}\cup\{w_{h,i},\ w_{h,i}+z_{h,j}:h,i,j\}
 \subset[0,1]
\]
meets $H$ whenever
\begin{align*}
 e_{h,i}&\le |w_{h,i}-x|\le L e_{h,i},\\
 d_{h,j}&\le |z_{h,j}|\le L d_{h,j}.
\end{align*}
\end{lemma}

\begin{proof}
\emph{Parameters.}
Set
\[
 k=\lceil 4/p\rceil,\quad C=\lceil 8L/p\rceil,\qquad
 q=p/(32L),\qquad m=C^k .
\]
The bound in Lemma~\ref{ph:digits} gives
\[
 \Delta\le p/16+2Lq=p/8,
 \qquad 1/(2k)\le p/8.
\]
Here $q<1/2$. We will allow an additional error $\delta=p/8$
for the frequencies contributed by stages after the selected stage.
These three errors together are at most $3p/8$.

\emph{Row distances and masks.}
Put $P=L+2$ and $\lambda=1/(2P)$. Choose a positive integer $D$
with $(1-\lambda^m)^D<p$ and write $N=Dm$. Number the pairs
$(h,i)$ consecutively by $n=(h-1)m+i$. Choose $e_n=e_{h,i}\in U$
with $e_1<1$ and
\[
 e_{n+1}<\frac{p}{100(L+1)N}e_n \qquad (n<N).
\]
After the last choice take $e_{N+1}>0$ satisfying the same bound
for $n=N$. This last number need not belong to $U$.

Choose independent uniform translates $M_n$ of the periodic sets
\[
 [0,e_n/2)+P e_n\mathbb Z,
\]
each translate being taken over one period. The fraction occupied
in a period is $\lambda$. Within stage $h$ let $I_h(y)$ be the
first index $i$ whose mask misses $y$, taking $I_h(y)=0$ if
all $m$ masks contain $y$. For any fixed $y$ the probability of
$I_h(y)=0$ is $\lambda^m$, independently across $h$.
Integration over $[0,1]$ gives a choice of translations such
that the set $H_0$ of points there with no zero label has measure
less than $p$.

Let $H_1$ be the subset of $[0,1]$ at distance at most
$a_n=(L+1)e_{n+1}$ from the boundary of some $M_n$, using
the corresponding $a_n$ for each $n$. There are at most
\[
 2\left(1+\frac{1+2a_n}{P e_n}\right)\le 4/e_n
\]
boundary points within distance $a_n$ of $[0,1]$, since
$a_n<1$, $e_n<1$ and $P\ge3$. Hence
\[
 |H_1|\le 8(L+1)\sum_{n=1}^N e_{n+1}/e_n<p.
\]

\emph{Labels at a surviving stage.}
Assume the configuration avoids $H_0\cup H_1$ and all reference
distances $d_{h,j}$ are below $e_{N+1}$. Pick $h$ with $I_h(x)=0$.
At position $n=(h-1)m+i$ the displacement from $x$ to $w_{h,i}$
is at most $L e_n$. At any preceding position $r<n$ this is
strictly less than $a_r$, so the membership test there is unchanged.
At position $n$ the displacement is at least $e_n$ and at most
$L e_n$. Two points of one occupied interval are less than $e_n/2$
apart, while two different occupied intervals have gap at least
$(P-1/2)e_n>L e_n$. As $x\in M_n$, we get $w_{h,i}\notin M_n$.
Consequently, for every row $i$ of this stage,
\begin{align}
 I_\ell(w_{h,i})&=I_\ell(x) \quad(\ell<h),\nonumber\\
 I_h(w_{h,i})&=i. \label{ph:row}
\end{align}
Since $w_{h,i}$ avoids $H_1$, the displacements $z_{h,j}$ preserve
\emph{every} mask at $w_{h,i}$. Indeed they have magnitude less
than $L e_{N+1}$, which is smaller than all the $a_r$.

\emph{Choosing the column distances.}
Use the same enumeration of the $m$ digit vectors in every stage.
For block $h$ write $F_{h,i}$ for the frequency in
Lemma~\ref{ph:digits} using the distances $d_{h,j}$, and put
$F_{h,0}=0$. Choose the blocks successively in order $D$ down to
$1$. At step $h$ put
\[
 S_h=\sum_{\ell>h}\max_{0\le i\le m}F_{\ell,i}.
\]
All terms are fixed, and $S_D=0$. Pick $d_{h,1}\in V$ with
\[
 0<d_{h,1}<\min\{e_{N+1},\,p/(8L(1+S_h))\}.
\]
Choose $d_{h,j+1}\in V$ below $q d_{h,j}$ successively. The
assumption on $V$ suffices for these finite choices. No step
uses the actual displacements $z_{h,j}$.

\emph{The last deletion.}
Put
\[
 B(y)=\sum_{\ell=1}^D F_{\ell,I_\ell(y)} .
\]
This is a measurable function with finite range. Integration in
the uniform shift $\gamma\in[0,1]$ gives a choice for which
\[
 H_2=\{y\in[0,1]:\dist{B(y)y+\gamma}<p\}
\]
has measure at most $2p$. Let $H=H_0\cup H_1\cup H_2$, so
$|H|<4p$.

Consider again a configuration avoiding $H_0\cup H_1$ and its
stage $h$. Set $t_j=z_{h,j}/d_{h,j}$, so $1\le|t_j|\le L$.
By \eqref{ph:row}, the first $h-1$ terms of $B(w_{h,i})$
sum to $A=\sum_{\ell<h}F_{\ell,I_\ell(x)}$ for every $i$.
The sum $R_i$ of terms after $h$ belongs to $[0,S_h]$, hence
$L d_{h,1}|R_i|<p/8$. Proposition~\ref{ph:phasehit} applies with
$\theta_j=j/k$. Take its row $i$ and then its column $j$ for
$\beta=B(w_{h,i})w_{h,i}+\gamma$ and $R=R_i$. Since all labels
agree at $w_{h,i}$ and $y=w_{h,i}+z_{h,j}$, this gives
\[
 \dist{B(y)y+\gamma}\le 3p/8<p .
\]
Thus $y\in H_2$, as required.
\end{proof}

\subsection{A single compact set for all bounds}

\begin{proof}[Proof of Theorem~\ref{ph:radial}]
Choose $0<p_M<1/8$ for positive integers $M$ so that
$\sum_M4p_M<\eta$. Apply Lemma~\ref{ph:large} with $L=M^2$, $p=p_M$ and
\[
 U_M=\{u_n/M:n\ge1\},\quad V_M=\{v_n/M:n\ge1\}.
\]
Write $H_M$ for the resulting set. The complement of their union
in $[0,1]$ has measure greater than $1-\eta$. By inner regularity
choose a compact $E$ in this complement still having measure
greater than $1-\eta$.

Suppose $x+r_i+s_j\in E$ for every $i,j$. Choose one integer $M$
such that for every $n$,
\[
 1/M\le |r_n|/u_n\le M,\qquad
 1/M\le |s_n|/v_n\le M .
\]
There is such an integer by the four bounds in the theorem.
In particular $r_n,s_n\to0$. Taking limits first in $j$ and
then in $i$ shows that $x+r_i\in E$ for every $i$ and $x\in E$.

For the finite configuration chosen at $M$, pick indices $a(h,i)$
and $b(h,j)$ such that
\[
 e_{h,i}=u_{a(h,i)}/M,\qquad d_{h,j}=v_{b(h,j)}/M .
\]
If a distance occurs several times, any representative index works.
Use $w_{h,i}=x+r_{a(h,i)}$ and $z_{h,j}=s_{b(h,j)}$.
The absolute displacements are between their reference distances
and $M^2$ times those distances. All the required points lie in
$E$, contradicting the conclusion for $H_M$.
\end{proof}

A simple example shows why the radial formulation is useful. On
$(0,1]$ define
\[
 f(u)=2^{-n}\qquad\text{if }2^{-n-1}<u\le2^{-n},
 \quad n=0,1,\ldots .
\]
Then $u\le f(u)<2u$, yet the map can identify arbitrarily many
distinct terms of a null sequence. For instance $2^{-n}$ and
$3\cdot2^{-n}/4$ have the same image for every $n$. One may make
this replacement on any subset of the indices of either sequence
and leave the other terms unchanged. The same $E$ in
Theorem~\ref{ph:radial} works for all these choices and all
independent sign choices. No control of the distances between
two noncentral points is used.

\clearpage
\appendix

\section{Approximate finite grids}
\label{gr:section}

We give a second proof of the two-summand theorem in which neither summand needs an accumulation point in the construction. In each pair of dilation ranges we use a finite number of points determined by the allowable measure of the deletion. The same argument works for a single pattern containing arbitrarily large approximate grids. These grids need not share any rows or columns.

Two issues arise. We need scales in two finite sets of unrelated diameters. Also, an error in a grid entry is multiplied by the \emph{entire} frequency assigned to its row, including potentially very large contributions from previous stages. We reserve a distance smaller than every column scale to control this error.

\subsection{Statements}

For a finite set $P\subset\R$ with at least two points put
\[
 \operatorname{sep}(P)=\min_{x,y\in P,\ x\ne y}|x-y|.
\]
Write $\delta(P,Q)$ for the smaller of the two separations of $P$ and $Q$. We denote cardinality by $\#$, Lebesgue measure by $|\cdot|$, and put $I=[0,1]$ and $J=[-2,-1]\cup[1,2]$.

\begin{theorem}[Uniform finite avoidance]\label{gr:finite}
For $0<p<1/8$ there is an integer $N(p)$ with the following property. Let $P,Q\subset\R$ be finite with at least $N(p)$ points each. Put $\delta=\delta(P,Q)$. Some relatively open $H\subset I$ of measure less than $4p$ meets every array contained in $I$ of the form
\begin{equation}\label{gr:array}
 z_{\xi,\zeta}=a+s\xi+t\zeta+e_{\xi,\zeta}
 \quad(\xi\in P,\ \zeta\in Q),
\end{equation}
where $a\in\R$, $s,t\in J$ and $|e_{\xi,\zeta}|\le\delta/100$.
\end{theorem}

The set $H$ may depend on $P,Q,p$. Once it has been chosen, the errors may be selected with knowledge of $H$. We impose no independence or regularity on them. There is no separation condition on the \emph{sums}, and different array entries may coincide.

For $A\subset\R$ nonempty let $d(y,A)=\inf_{x\in A}|y-x|$.

\begin{theorem}[Dense approximate grids]\label{gr:dense}
Let $n$ run through an unbounded sequence of increasing integers. For each $n$ let $P_n,Q_n$ be sets of $n$ real numbers and $R_n\ge0$. Assume that for some fixed $\alpha>0$ at least $\alpha n^2$ pairs in $P_n\times Q_n$ satisfy the distance bound below and that the indicated limit holds.
\[
 d(\xi+\zeta,A)\le R_n,
 \qquad
 \frac{R_n}{n\delta(P_n,Q_n)}\longrightarrow0 .
\]
Then for every $\eta>0$ some compact $E\subset I$ of measure greater than $1-\eta$ contains no $a+sA$ with $a\in\R$ and $s\ne0$.
\end{theorem}

The proportion counts pairs, even when many pairs have the same sum. The case $R_n=0$ only requires the indicated sums to belong to $\overline A$. In the approximate case $R_n$ can greatly exceed $\delta(P_n,Q_n)$. We will select more widely spaced rows and columns while retaining enough good pairs.

\subsection{Scales in a finite set}

\begin{lemma}\label{gr:extract}
Let $0<\varepsilon<1/4$, $q=\lceil10/\varepsilon\rceil$ and $L\ge1$ be an integer. Any finite real set $S$ of diameter at most $2$ with $\#S\ge2q^{L+1}$ contains distinct points $c,y_1,\ldots,y_L$ whose distances $d_i=|y_i-c|$ satisfy
\[
 d_1<1,\qquad d_{i+1}\le\varepsilon d_i\quad(i<L).
\]
\end{lemma}
\begin{proof}
Partition the convex hull into $q$ equal intervals, assigning each shared endpoint to one part. Keep the points of a most populated part. This operation retains at least a $1/q$ fraction of the points and reduces the diameter by a factor of at least $q$.

Apply the operation once to obtain $S_0$ of diameter at most $2/q<1$. Apply it $L$ more times to obtain nested sets $S_1,\ldots,S_L$. Each $S_i$ has at least $2q^{L-i}$ points. At step $i\ge1$ choose as $y_i$ the endpoint of the hull of $S_{i-1}$ farther from the midpoint of the selected part, resolving ties arbitrarily. Both endpoints belong to $S_{i-1}$. If its diameter is $D_{i-1}$, the chosen endpoint is at distance at least $D_{i-1}/2$ from the midpoint. Every point of $S_i$ therefore has distance at least $(1/2-1/(2q))D_{i-1}$ from $y_i$.

Take any $c\in S_L$. Each $y_i$ lies outside $S_i$ while every later choice lies inside it. This gives distinctness. For $i<L$, both $y_{i+1}$ and $c$ belong to $S_i$, so
\[
 \frac{d_{i+1}}{d_i}
 \le\frac{1/q}{1/2-1/(2q)}
 =\frac{2}{q-1}\le\varepsilon .
\]
The diameter of $S_0$ gives the first bound.
\end{proof}

\subsection{Comparing the two lists of scales}

Fix $p$ as in Theorem~\ref{gr:finite}. Take
\[
 C=\lceil100/p\rceil,\quad k=C,\quad m=(2C)^k,
\]
and choose a positive integer $D$ with $(1-16^{-m})^D<p$. Set
\[
 \begin{aligned}
 M&=Dm,\qquad L=M+Dk+1,\\
 \varepsilon&=p/(10^5 L),\qquad q=\lceil10/\varepsilon\rceil,\\
 N(p)&=2q^{L+1}.
 \end{aligned}
\]
There are $M$ row tests, $Dk$ chosen column offsets and one distance held in reserve. In particular
\[
 80M\varepsilon<p,\quad Dk\varepsilon<p/10^5,\quad
 \frac{4\varepsilon}{1-\varepsilon}<\frac1C .
\]
The last inequality follows from $C\le101/p$.

If no admissible array fits in $I$, take $H=\varnothing$. Otherwise, comparing extreme rows in a single column of any array that fits gives $\operatorname{diam}(P)\le1+\delta/50$, since $|s|\ge1$. The same bound holds for $Q$. As $\delta\le\operatorname{diam}(P)$, we have $\delta\le50/49$. Both diameters are below $2$.

Apply Lemma~\ref{gr:extract} to both factors. Swap them if needed so that the $M$th distance in the first list is at least the $M$th distance in the second. This merely transposes the array and exchanges $s,t$, which range over the same set. Call the factors $P,Q$ in this order and their anchors $\xi_0,\zeta_0$.

Take the first $M$ recorded points $\xi_n$ of $P$ and put $u_n=|\xi_n-\xi_0|$. Index them by $n=(h-1)m+i$ with $1\le h\le D$ and $1\le i\le m$. In $Q$ skip the first $M$ recorded points. Take the next $Dk$ in groups of $k$, assigning the groups to stages $h=D,D-1,\ldots,1$ in that order. Within each group use indices $j=1,\ldots,k$ in the original order. Denote these points by $\zeta_{h,j}$ and put
\[
 v_{h,j}=\zeta_{h,j}-\zeta_0,\qquad
 v_*=\min_{h,j}|v_{h,j}|.
\]
The $v_{h,j}$ are signed. By the comparison at position $M$ and the decrease of both lists,
\begin{equation}\label{gr:comparison}
 \begin{aligned}
 u_{n+1}&\le\varepsilon u_n,\\
 \max_{h,j}|v_{h,j}|&\le\varepsilon u_M,\\
 |v_{h,j+1}|&\le\varepsilon|v_{h,j}|,\\
 |v_{h,j}|&\le\varepsilon|v_{\ell,r}|\quad(\ell>h).
 \end{aligned}
\end{equation}
The final unused point of $Q$ has distance at least $\delta$ from $\zeta_0$ and at most $\varepsilon v_*$ from it. Consequently
\begin{equation}\label{gr:reserve}
 \delta\le\varepsilon v_*.
\end{equation}
Thus all column scales are much smaller than all row scales, while even the smallest column scale is large compared with the allowed errors.

\subsection{Keeping the row labels stable}

Consider an arbitrary array \eqref{gr:array} as in Theorem~\ref{gr:finite}. Use its actual entries, including their errors, as the base point and row centers
\[
 x=z_{\xi_0,\zeta_0},\qquad
 w_{h,i}=z_{\xi_n,\zeta_0},\quad n=(h-1)m+i .
\]
Subtracting two entries changes the error bound to $\delta/50$. Since $u_n\ge\delta$ and $1\le |s|\le2$, we have
\begin{equation}\label{gr:row}
 0.9u_n\le |w_{h,i}-x|\le 2.1u_n.
\end{equation}
The entries in this row at the columns of stage $h$ satisfy
\begin{equation}\label{gr:entry}
 z_{\xi_n,\zeta_{h,j}}=w_{h,i}+t v_{h,j}+e,
 \qquad |e|\le\delta/50.
\end{equation}
Here $e$ denotes the difference of the two entry errors. It can vary with all three indices.

At position $n$ let $M_n$ be a translate of
\[
 [0,u_n/2)+8u_n\mathbb Z .
\]
Given $z$, let $I_h(z)$ be the first index $i$ of stage $h$ with $z\notin M_{(h-1)m+i}$. If there is no such index, put $I_h(z)=0$.

Choose the translates independently and uniformly over their periods. At fixed $x$, the chance of membership at a single position is $1/16$. Thus $I_h(x)=0$ has probability $16^{-m}$, independently across stages. Integrating over $I$, the expected measure of the set
\[
 H_0=\{x\in I:I_h(x)\ne0\text{ for every }h\}
\]
is $(1-16^{-m})^D<p$. Fix translates with $|H_0|<p$. This choice uses only the scales and the budget, so it works simultaneously for the arrays under consideration.

Let $H_1$ consist of all points in $I$ within distance $4\varepsilon u_n$ of the boundary of $M_n$ for at least one $n$. The boundary comprises two arithmetic progressions of step $8u_n$. The interval obtained by enlarging $I$ by $4\varepsilon u_n$ at each end contains at most
\[
 2\left(1+\frac{1+8\varepsilon u_n}{8u_n}\right)
 \le 10/u_n
\]
boundary points at this position, since $u_n<1$. Each costs at most $8\varepsilon u_n$ in measure. Hence $|H_1|\le80M\varepsilon<p$.

Suppose the array avoids $H_0\cup H_1$. The base $x$ has a stage $h$ with $I_h(x)=0$. For each $i$ set $w=w_{h,i}$ and $n=(h-1)m+i$. At any position $r<n$ we have
\[
 |w-x|\le 2.1u_n\le 2.1\varepsilon u_r.
\]
The margin at $x$ ensures agreement on all these tests. At position $n$, $x$ belongs to $M_n$. The displacement \eqref{gr:row} exceeds an interval length $u_n/2$ but is smaller than the gap $15u_n/2$. Thus $w$ lies outside $M_n$ regardless of the sign of the displacement. We conclude that
\begin{equation}\label{gr:label}
 I_\ell(w)=I_\ell(x)\quad(\ell<h),\qquad I_h(w)=i .
\end{equation}

For each entry $z$ in \eqref{gr:entry} we have
\[
 |z-w|\le2|v_{h,j}|+\delta/50\le3\varepsilon u_M,
\]
by \eqref{gr:comparison} and \eqref{gr:reserve}. The margin at $w$ is at least $4\varepsilon u_M$ for every test. It follows that $I_\ell(z)=I_\ell(w)$ for \emph{every} stage $\ell$, including those after $h$. This second use of the boundary deletion requires survival of the actual row centers, which is why we chose them from the array.

\subsection{Controlling the perturbed phases}

Enumerate $\{0,\ldots,2C-1\}^k$ as $b_1,\ldots,b_m$. Write $b_{i,j}$ for the $j$th digit of $b_i$, and put
\[
 B_{h,0}=0,\qquad
 B_{h,i}=\sum_{j=1}^k\frac{b_{i,j}}{C v_{h,j}} .
\]
A frequency can be negative because the differences in the denominators are signed. Write $\dist{y}$ for distance to the nearest integer.

\begin{lemma}\label{gr:phase}
For any stage $h$, any $A_0\in\R$ and $t\in J$, there exists an index $i$ for which, simultaneously for $1\le j\le k$,
\[
 \dist{t v_{h,j}(A_0+B_{h,i})-j/k}<3/C .
\]
\end{lemma}
\begin{proof}
Write $v_j=v_{h,j}$ and choose digits in the order $k,k-1,\ldots,1$. Once the digits with indices above $j$ are fixed, the phase up to this step is
\[
 t v_j A_0+
 \sum_{r>j}\frac{t v_j b_r}{C v_r}+\frac{t b_j}{C}.
\]
The coefficient of $b_j$ is independent of the sign of $v_j$. As $b_j$ goes from $0$ to $\lceil C/|t|\rceil-1$, its contribution modulo one has maximal circular gap at most $|t|/C$. Indeed the multiples for positive $t$ are successive steps of that length, with the last gap at most one step, and negative $t$ gives a reflection. Choose a digit bringing the phase within $2/C$ of $j/k$ modulo one. The remaining choices change this phase by at most
\[
 4\sum_{r<j}|v_j/v_r|
 \le \frac{4\varepsilon}{1-\varepsilon}<1/C .
\]
The completed vector determines the required $i$.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{gr:finite}]
Define
\[
 B(z)=\sum_{\ell=1}^D B_{\ell,I_\ell(z)} .
\]
This measurable function has finite range. For $\gamma$ uniform on $[0,1]$ the expected measure of
\[
 H_2=\{z\in I:\dist{B(z)z+\gamma}<p\}
\]
is $2p$, by integration in $\gamma$ at each fixed $z$. Choose $\gamma$ giving measure at most $2p$.

For an array avoiding $H_0\cup H_1$, fix $h$ as in \eqref{gr:label}. All its indicated rows have the same contribution from stages before $h$, namely
\[
 A_0=\sum_{\ell<h} B_{\ell,I_\ell(x)}.
\]
Take $i$ from Lemma~\ref{gr:phase} with this $A_0$, and set $w=w_{h,i}$. Then
\[
 B(w)=A_0+B_{h,i}+T_w,\qquad
 T_w=\sum_{\ell>h}B_{\ell,I_\ell(w)} .
\]
For any $j$, each term contributing to $t v_{h,j}T_w$ has absolute value at most $4\varepsilon$, by the last bound of \eqref{gr:comparison} and the digit range. There are at most $Dk$ terms. The entry error multiplies all terms in $B(w)$, including those from before $h$. For these we use the reserved distance. In detail,
\[
 \begin{aligned}
 |t v_{h,j} T_w|&\le4Dk\varepsilon,\\
 |B(w)|&\le 2Dk/v_*,\\
 |e B(w)|&\le Dk\delta/(25v_*)\le Dk\varepsilon/25.
 \end{aligned}
\]
These bounds allow arbitrary signs and dependencies.

Choose $j$ so that $\dist{B(w)w+\gamma+j/k}\le1/(2k)$, using the equally spaced grid on the circle. The corresponding entry $z$ from \eqref{gr:entry} has $B(z)=B(w)$. The triangle inequality on the circle now gives
\[
 \begin{aligned}
 \dist{B(z)z+\gamma}
 &\le \frac1{2k}+\frac3C+4Dk\varepsilon
                  +\frac{Dk\varepsilon}{25}\\
 &<p .
 \end{aligned}
\]
Here $k=C\ge100/p$ and $Dk\varepsilon<p/10^5$. Thus $z\in H_2$.
The measurable union $H_0\cup H_1\cup H_2$ has measure strictly below $4p$. By outer regularity it is contained in a relatively open subset of $I$ of measure still below $4p$. This is the required $H$.
\end{proof}

\subsection{Two infinite summands revisited}

Let $X,Y$ be any infinite real sets. Choose positive $p_{r,q}<1/8$ indexed by $(r,q)\in\mathbb Z^2$ so that $\sum_{r,q}4p_{r,q}<\eta$. For each pair select \emph{any} $N(p_{r,q})$ points from $2^rX$ and as many from $2^qY$. Apply Theorem~\ref{gr:finite} to these two finite sets with budget $p_{r,q}$, obtaining a relatively open deletion $H_{r,q}$. The set
\[
 E=I\setminus\bigcup_{r,q} H_{r,q}
\]
is compact and has measure greater than $1-\eta$.

If $a+sX+tY\subset E$ with $st\ne0$, choose integers $r,q$ such that $2^{-r}s,2^{-q}t\in J$. The selected points in the corresponding pair of bands, with these normalized multipliers, give an array \eqref{gr:array} in $E$ with all errors zero. This contradicts the defining property of $H_{r,q}$. The proof applies to bounded and unbounded sets alike. It uses no limit points, since the extraction lemma places both anchors in the selected factors.

\subsection{Extracting a complete grid}

The passage from a positive fraction of pairs to a fixed complete rectangle uses the elementary common-neighbor count underlying the K\H{o}v\'ari--S\'os--Tur\'an theorem \cite{kst}. We give it explicitly because we need both a density guarantee and a lower bound on the separation in each factor.

\begin{lemma}\label{gr:bipartite}
Fix $0<\alpha\le1$ and an integer $r\ge2$. In a bipartite graph with parts of sizes $u,v$ and at least $\alpha uv$ edges there is a complete $r$ by $r$ subgraph once both $u,v$ are sufficiently large in terms of $\alpha,r$.
\end{lemma}
\begin{proof}
At least $\alpha v/2$ vertices of the second part have degree at least $\alpha u/2$. Otherwise summing the trivial bound $u$ on those vertices and $\alpha u/2$ on the rest would give fewer than $\alpha uv$ edges. Count pairs consisting of a vertex of the second part and an $r$-subset of its neighbors. Some $r$-subset in the first part has at least
\[
 \frac{\alpha v}{2}
 \frac{\binom{\lfloor\alpha u/2\rfloor}{r}}{\binom{u}{r}}
\]
common neighbors. For $u\ge4r/\alpha$ each of the $r$ factors in the quotient is at least $\alpha/4$. Hence the displayed lower bound is at least $r$ for all sufficiently large $v$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{gr:dense}]
First fix a dilation band $2^jJ$ with $j\in\mathbb Z$ and a budget $0<p<1/8$. We will construct a relatively open $H\subset I$ of measure less than $4p$ that meets every $a+sA$ contained in $I$ with $s\in2^jJ$.

At size $n$ write $\delta_n=\delta(P_n,Q_n)$ and use the integer
\[
 b_n=1+\left\lceil400R_n/\delta_n\right\rceil.
\]
By hypothesis $b_n/n\to0$. Order each factor increasingly and partition its indices into residue classes modulo $b_n$. Within any one class two distinct points are separated by at least $b_n\delta_n$, since the distance is a sum of at least $b_n$ consecutive gaps. Every class has at least $\lfloor n/b_n\rfloor$ points, which tends to infinity.

Call pairs satisfying the distance bound good. Their overall density is a weighted average of the densities in pairs of classes, the weights being the numbers of pairs in the corresponding rectangles divided by $n^2$. Some pair of classes therefore has density at least $\alpha$. Apply Lemma~\ref{gr:bipartite} within these classes with $r=N(p)$. For sufficiently large $n$ we obtain $r$-point sets $P'\subset P_n$ and $Q'\subset Q_n$ with all pairs good and
\[
 \delta(P',Q')\ge b_n\delta_n .
\]

For each such pair choose $y_{\xi,\zeta}\in A$ with
\[
 |y_{\xi,\zeta}-(\xi+\zeta)|<b_n\delta_n/300.
\]
This is possible since $R_n<b_n\delta_n/400$ and the distance is an infimum. The choices need not be distinct.

Apply Theorem~\ref{gr:finite} to $2^jP',2^jQ'$ to obtain $H$. If $s=2^j\lambda$ with $\lambda\in J$, the entries
\[
 a+s y_{\xi,\zeta}
 =a+\lambda(2^j\xi)+\lambda(2^j\zeta)+e_{\xi,\zeta}
\]
have errors satisfying
\[
 |e_{\xi,\zeta}|<\frac{2\cdot2^j b_n\delta_n}{300}
 \le\frac{\delta(2^jP',2^jQ')}{100}.
\]
Whenever $a+sA\subset I$ these entries lie in $I$, so one lies in $H$. This proves the assertion for the chosen band.

Finally choose $p_j\in(0,1/8)$ with $\sum_{j\in\mathbb Z}4p_j<\eta$. Remove the corresponding relatively open sets from $I$. Their complement is compact, has measure greater than $1-\eta$ and avoids every required copy, since the bands cover $\R\setminus\{0\}$.
\end{proof}

\subsection{Examples and the size of the errors}

\paragraph{Finite sums with collisions.}
Suppose $A$ contains translates of the sets of all subset sums of arbitrarily long lists of nonzero reals. Split each list into two parts of lengths differing by at most one. The subset sums of a part of length $d$ include at least $d+1$ distinct numbers. Indeed adjoining a nonzero summand $v$ replaces the current finite set $S$ by $S\cup(S+v)$, strictly increasing its size because one extreme point moves beyond $S$. Translate one family of sums by the given translation. The two families now supply exact grids in $A$, after reducing the larger cardinality if needed. Theorem~\ref{gr:dense} applies with $\alpha=1$ and $R_n=0$. Neither distinct subset sums nor distinct grid entries are necessary.

\paragraph{A sequence without exact rectangles.}
For $n\ge2$ let $h_n=2^{-n-3}/n^2$ and take
\[
 \begin{aligned}
 P_n&=\{2^{-n}+i h_n:0\le i<n\},\\
 Q_n&=\{j n h_n:0\le j<n\},
 \end{aligned}
\]
where the indices are integers. The $n^2$ sums are distinct and $\delta(P_n,Q_n)=h_n$. Move each sum to a point strictly between it and its translate by $h_n/1000$, choosing the points successively over all blocks so as to avoid the rational span of all previously chosen points. Each excluded span is countable. The resulting set $A$ is linearly independent over $\mathbb Q$, and its enumeration in order of blocks tends to zero. Theorem~\ref{gr:dense} applies with $R_n=h_n/1000$.

In fact $\overline A=A\cup\{0\}$ contains no exact two by two grid with both factors of size two. In such a grid the sum of one diagonal equals the sum of the other. An entry on one diagonal cannot equal one on the other since any such two positions share a row or a column. Thus the equality gives a nontrivial rational relation after omitting any zero entries, even if the two entries on a diagonal coincide. This example distinguishes the exact and approximate hypotheses without claiming that other avoidance criteria fail for this sequence.

\paragraph{The error threshold.}
Replacing $R_n/(n\delta(P_n,Q_n))\to0$ by boundedness would admit every nonempty pattern $A$. For $x\in A$ take $P_n=x+\{0,\ldots,n-1\}$ and $Q_n=-\{0,\ldots,n-1\}$. All sums are within $n-1$ of $x$, and the factor separation is one. In particular the weakened criterion would apply to the singleton $\{x\}$, whose translates occur in every nonempty set. This shows the limitation of a bounded-ratio assumption for the theorem as stated, which allows arbitrary nonempty patterns.

\begingroup
\small
\clearpage
\phantomsection
\endgroup

\end{document}